\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{upquote}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={Edge-ordered Ramsey numbers of degenerate graphs}
}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{22A4}{\ensuremath{\top}}
\newtheorem{theorem}{Theorem}
\newcommand{\redge}{r_{\mathrm{edge}}}

\title{Edge-ordered Ramsey numbers of degenerate graphs}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
The edge-ordered Ramsey number of a graph $H$ with a linear order on its edges is the least $N$ for which some edge-ordered graph on $N$ vertices contains, in every coloring of its edges with two colors, a copy of $H$ in one color with its edges in the prescribed order. We prove that this number is at most $n^{Cd}$ for every edge-ordered $d$-degenerate graph on $n$ vertices, where $C$ is an absolute constant. This was conjectured by Jacob Fox and Ray Li, who proved a bound whose exponent grows like $d^3\log d$. A single edge-ordered complete graph works for all such graphs and all orders of their edges. With $d=n$ this gives one graph with $2^{O(n\log n)}$ vertices for all edge-ordered graphs on $n$ vertices. By a count of Fox and Li this is the right order in the exponent. They had such a bound for graphs of bounded chromatic number. The order comes from a random tree of nested vertex sets, and copies are built by choosing one vertex at a time so that an explicit potential stays small. The results are checked in Lean.

This work has not yet been reviewed by experts. The proofs, the Lean formalization and the text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

How many vertices must an edge-ordered graph have so that every coloring of its edges with two colors contains a given edge-ordered graph $H$ in one color and in the prescribed order? Fox and Li \cite{fl2020} conjectured in 2019 that $n^{Cd}$ suffice, with an absolute constant $C$, when $H$ is $d$-degenerate on $n$ vertices. We prove this.

An \emph{edge-ordered graph} is a graph with a linear order on its edges. A \emph{copy} of an edge-ordered graph $H$ in another one is a subgraph with an isomorphism from $H$ that preserves the order of the edges. The \emph{edge-ordered Ramsey number} $\redge(H)$ is the least $N$ such that some edge-ordered graph on $N$ vertices contains, for every coloring of its edges with two colors, a copy of $H$ in one color. Balko and Vizer \cite{bv2020} proved that it always exists. A graph is \emph{$d$-degenerate} if every nonempty induced subgraph has a vertex of degree at most $d$.

\begin{theorem}\label{thm:main}
There is a constant $C$ such that the following hold for all integers $d,n\ge1$.

\textup{(a)} Every edge-ordered $d$-degenerate graph $H$ on $n$ vertices satisfies $\redge(H)\le n^{Cd}$.

\textup{(b)} There is an edge-ordered complete graph on at most $n^{Cd}$ vertices such that, for every coloring of its edges with two colors, there is one color in which it contains a copy of every $d$-degenerate graph on $n$ vertices with every order on its edges.
\end{theorem}

Part (a) is Conjecture~8.2 of Fox and Li \cite{fl2020}, stated again as Conjecture~5 in Balko's survey \cite{balko2026}. Fox and Li proved $\redge(H)\le n^{600d^3\log_2(d+1)}$ \cite[Theorem~1.6]{fl2020}. They also conjecture that the exponent in part (a) cannot be improved beyond the constant $C$ \cite[Conjecture~8.3]{fl2020}, which we do not address. Fox and Li also bound $\redge(H)$ in terms of the chromatic number of $H$ (their Theorem~8.4, quoted below), which is at most $d+1$ for a $d$-degenerate graph \cite[Section~2.1]{fl2020}. Part (b) implies part (a). Fox and Li, too, choose their graph from $n$ and $d$ alone \cite[Section~6]{fl2020}.

Fox and Li call an edge-ordered graph \emph{Ramsey universal} for a family of edge-ordered graphs if every coloring of its edges with two colors has a color in which it contains a copy of every member \cite[Definition~8.1]{fl2020}. Part (b) gives such a graph for the $d$-degenerate ones. Fox and Li found such graphs with $2^{O(nt(\log n)(\log t))}$ vertices for the edge-ordered graphs on $n$ vertices of chromatic number at most $t$, where $t\ge2$, and with $2^{100n^2\log_2^2n}$ vertices for all edge-ordered graphs on $n$ vertices \cite[Theorems~8.4 and~1.2]{fl2020}. By their count, $2^{\Omega(n\log n)}$ vertices are needed in both cases \cite[Section~8]{fl2020}. Let $u(n)$ be the least number of vertices of an edge-ordered graph that is Ramsey universal for all edge-ordered graphs on $n$ vertices. Every graph on $n$ vertices is $n$-degenerate, so Theorem~\ref{thm:main}(b) bounds $u(n)$.

\begin{theorem}\label{thm:all}
There is a constant $C$ such that, for all $n\ge1$, \textup{(a)} $u(n)\le n^{Cn}$ and \textup{(b)} $u(n)\ge n^{n/5}$. Moreover, \textup{(c)} $u(n)\le n^{85800000000\,n}$ for all $n\ge12500000$.
\end{theorem}

So $u(n)=2^{\Theta(n\log n)}$. For graphs of bounded chromatic number Fox and Li already found this order \cite[Section~8.2]{fl2020}. Part (b) is the count of Fox and Li. Part (a) is Theorem~\ref{thm:main}(b) with $d=n$, and part (c) follows from the same proof with less padding. We have not tried to make the constants small.

By Theorem~\ref{thm:main}(a) with $d=n$, every edge-ordered complete graph $H$ on $n$ vertices has $\redge(H)\le2^{O(n\log n)}$. Fox and Li note that $\redge(H)$ is at least exponential in $n$ \cite[Section~8.1]{fl2020}. Their upper bound is $2^{100n^2\log_2^2n}$ \cite[Corollary~1.3]{fl2020}. Balko and Vizer \cite{bv2020} and Fox and Li \cite[Section~8.1]{fl2020} raise the question whether $2^{O(n)}$ is enough, and this stays open. All our results are for two colors, and we do not treat more.

Fox and Li order the edges uniformly at random \cite[Sections~2 and~6]{fl2020}. Where greedy embedding fails in one color, they find a cut, that is, two sets of vertices with few edges of that color between them in a shorter interval of the order. After $O(d)$ such steps they have $d+1$ sets with few edges of one color between them, assign the vertices of $H$ to them by a proper coloring of $H$, and embed greedily in the other color. The last interval may hold only a fraction $n^{-O(d)}$ of all pairs, and the cuts are sparser than that. We keep the repeated splitting and the greedy order. As Conlon, Fox and Sudakov \cite[Section~2]{cfs2012} do for graphs of bounded maximum degree without orders, we share $d$ among the sets, and cuts are cheaper in sets with a smaller share. They divide the vertices of $H$ among the sets in advance. The main new step is the host. Its vertex sets shrink together with the intervals, so the density of an interval inside them stays at least $n^{-O(1)}$. We know of no earlier use of such a host. Two smaller changes go with it: a vertex of $H$ gets its set only when it is placed, and cheap cuts are discarded when a much sparser one appears below them. Without orders, Fox and Sudakov \cite[Theorem~1.4]{fs2008} have one graph on $n^{O(d\log t)}$ vertices that is universal in the same sense, even for induced copies, for the $d$-degenerate graphs on $n$ vertices of chromatic number at most~$t$, where $d,t\ge2$.

\section{Idea of the proof}

This is an outline of the proof in Lean (Section~\ref{sec:lean}); \texttt{lean/README.md} lists the Lean files for each step. We may assume $d<n$. A $d$-degenerate graph is $d'$-degenerate for all $d'\ge d$, and isolated vertices can be added to $H$, so we may assume that $d$ is large and that $n$ exceeds a large power of $d$.

\emph{The order.} Take a tree of depth $O(d)$ whose nodes carry nested sets of vertices of the complete graph. Each node has polynomially many ordered bins, and each bin has polynomially many children, whose sets are random subsets of the set of the node. A child keeps each vertex with probability $n^{-17}$, and a node has $n^{34}$ children. Every pair of vertices lies in the sets of only polynomially many nodes. So a random label can assign each pair to at most one bin of one node, in such a way that the pairs assigned to a given bin look like a random graph of density $n^{-7}$, the \emph{terminal graph} of the bin. Order the pairs lexicographically along the tree. At each node, every pair in or below an earlier bin then comes before every pair in or below a later one. So it is enough to find a node at which the edges of $H$ can be placed in bins that increase with their order.

\emph{The node.} Now color the edges. Walk down the tree from the root and keep a binary tree of cuts of the current vertex set. A set at depth $k$ in the tree of cuts has \emph{capacity} $8(d+1)(3/4)^k$, rounded up to an integer; sets of capacity 1 are not split. Give a leaf of this second tree at depth $k$ weight $2^{-k}$. Suppose that leaves $A$ of total weight over $1/2$ each contain, in more than a fraction $a/(26(d+1))$ of the bins, where $a$ is the capacity of $A$, disjoint pairs $X,Y$ with very few edges of one color between them, and that these pairs cover a large enough part of $A$. When we speak of pairs $X,Y$ in a bin, we count only the edges assigned in or below that bin. Here $|X|=|Y|$ is a fraction of $|A|$ set by the depth, $n^{-O(a)}$ for cheap cuts, and the total loss of size along a branch is at most a factor $n^{O(d)}$. Then choose a suitable bin, split each leaf $A$ that has such pairs there along one of them, and move to a child of the bin. In the tree of cuts the much sparser cuts come first, and the cheap ones lie below them in blocks. If a leaf $A$ has pairs in that bin that are much sparser still, one split along such a pair replaces the whole block of cheap cuts that contains $A$, and the other sets of the block are dropped. A split at depth $k$ counts as progress at least $2^{-k}$ divided by the capacity. A split that replaces cheap cuts gets extra progress, so the total still grows by at least as much as if every leaf with such pairs had been split. The reciprocals of the capacities grow geometrically with the depth and stop at 1, and cheap cuts occur only at small depths. So the total progress, including the extra, is at most 5, and the walk stops after $O(d)$ steps. A product inequality along the tree of cuts, similar to the one in \cite[proof of Lemma~3.2]{fs2008}, then gives one color and a family of its sets, called \emph{parts}, of total capacity at least $5(d+1)$, with few edges of the other color between any two parts, and in at least half of the bins no part of capacity more than 1 contains such a collection of pairs. Between two parts we count the edges assigned in or below the node. No edge of $H$ is placed inside a part of capacity 1. The color, the parts and these bins do not depend on $H$. There are more of these bins than edges of $H$, so we can assign to the edges of $H$ bins that increase with their order.

\emph{The embedding.} Place the vertices of $H$ in an order in which each has at most $d$ earlier neighbors. For each vertex not yet placed keep a probability distribution on every part. When $x$ is placed in a part, the distributions of each later neighbor $y$ of $x$ change in that part by a transport kernel supported on edges of the right color in or below the bin of the edge $xy$, which exists by the minimax theorem, and in every other part by restriction to the terminal graph of that bin. A part is closed to a vertex once the number of its earlier neighbors there reaches the capacity, or too many of them lie in small exceptional sets that depend on the bin. An explicit potential controls the exceptional sets, the edges of the wrong color between parts and the densities that the kernels need. Its average over the choice of the image of $x$ hardly grows, so some choice keeps it small. The total capacity exceeds $d$ by enough that every vertex has an open part at its turn.

\emph{Inheritance.} All this rests on one fact. For a bounded matrix, consider the largest sum over a rectangle, weighted by two distributions without large atoms. Restrict both to neighborhoods in terminal graphs of a random vertex, itself drawn from a distribution without large atoms, and rescale them. Then the average of this maximum hardly grows, even if the two neighborhoods depend on each other. To prove it we approximate the matrix by a sum of few rectangles, as in the cut decomposition of Frieze and Kannan \cite{fk1999}, and restrict one side at a time.

\section{Formal verification}\label{sec:lean}

Theorems~\ref{thm:main} and~\ref{thm:all} are proved in Lean~4 with Mathlib from the definitions above, with no cited theorem assumed. The files (Lean 4.34.0, Mathlib commit \texttt{5ed2965256}) are at
\begin{center}\small\url{https://github.com/6/clank-lab/tree/edge-ordered-ramsey-v1/results/edge-ordered-ramsey}\end{center}
with build instructions. Running \texttt{lake build} in \texttt{lean/} checks all statements and the axioms they use. The statements are in \texttt{Challenge.lean}. Theorem~\ref{thm:main}(a) is
{\footnotesize\begin{verbatim}
theorem conjecture82 : ∃ C : ℕ, ∀ d n : ℕ, 1 ≤ d → 1 ≤ n → ∀ H : SimpleGraph (Fin n),
    Degenerate H d → ∀ oH : LinearOrder H.edgeSet,
      (hosts H oH).Nonempty ∧ edgeRamsey H oH ≤ n ^ (C * d)
\end{verbatim}}
Here \texttt{Degenerate H d} says that every nonempty induced subgraph of $H$ has a vertex of degree at most $d$, \texttt{oH} is the order on the edges of $H$, and \texttt{hosts H oH} is the set of all $N$ for which some edge-ordered graph on $N$ vertices has a copy of $H$ in one color for every coloring of its edges with two colors. The number \texttt{edgeRamsey H oH} is the infimum of this set. The first clause ensures that the set is not empty, so the infimum is its least element and equals $\redge(H)$. These are the definitions of Fox and Li \cite[Section~1]{fl2020}, with two colors. Theorem~\ref{thm:main}(b) is
{\footnotesize\begin{verbatim}
theorem one_host : ∃ C : ℕ, ∀ d n : ℕ, 1 ≤ d → 1 ≤ n → ∃ N ≤ n ^ (C * d),
    ∃ oG : LinearOrder (⊤ : SimpleGraph (Fin N)).edgeSet,
      ∀ col : (⊤ : SimpleGraph (Fin N)).edgeSet → Bool, ∃ c : Bool,
        ∀ H : SimpleGraph (Fin n), Degenerate H d → ∀ oH : LinearOrder H.edgeSet,
          ∃ f : H.Copy (⊤ : SimpleGraph (Fin N)),
            (∀ e, col (f.toHom.mapEdgeSet e) = c) ∧
            ∀ e e', oH.lt e e' → oG.lt (f.toHom.mapEdgeSet e) (f.toHom.mapEdgeSet e')
\end{verbatim}}
Here \texttt{⊤} is the complete graph, \texttt{col} is the coloring, and \texttt{f} is an injective map that sends edges of $H$ to edges, all of color \texttt{c} and in the prescribed order. Parts (a), (b) and (c) of Theorem~\ref{thm:all} are \texttt{universalNumber\_le}, \texttt{le\_universalNumber} and \texttt{universalNumber\_le\_large} in the same file. There $u(n)$ is \texttt{universalNumber n}, again an infimum over a set that is shown not to be empty, and (b) is stated as $n^n\le u(n)^5$. The proofs use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\end{document}